\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1.03in]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\numberwithin{equation}{section}
\title{Second-Order Extremal Asymptotics for Unit Fractions\\ and Dickman Phase Transitions}
\author{Pengcheng Chen}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $E(N)$ denote the largest cardinality of a subset of $[1,N]$ with no reciprocal subsum equal to one. Refining the first-order theorem of Liu--Sawhney, we obtain the second-order formula
\[
 E(N)=(1-e^{-1})N+\bigl(\mathcal C(2/e)+o(1)\bigr)\frac{N\log\log N}{\log N},
\]
Here $\rho$ is the Dickman function and $\mathcal C(a)$ is the integral of the positive part of $a-1+\rho(v)$ over $[0,\infty)$. Numerically, $\mathcal C(2/e)\approx1.0871215914020186$. The lower bound is an explicit construction. The converse combines a uniform deletion-cost ledger for prime-power classes with sparse modular repairs and scalar exact completion on the actual rational lattice. At the local scale $x=\lfloor(\log p)^v\rfloor$ we establish the limiting deletion fraction $1-\rho(v)$ for modular inverse zero sums, together with stability and a sparse common pool representing every residue after subcritical deletions. We include the fine- and coarse-scale completion proofs. The global asymptotic does not use the companion entropy and mixing results; their implications are recorded separately.
\end{abstract}

\section{Main results}\label{sec:main}
Throughout, intervals of integers are intersected with $\N$, and logarithms are natural. For a finite set $A$ of positive integers write $R(A)=\sum_{n\in A}1/n$, with $R(\varnothing)=0$. For $1\le x<p$, let
\[
 \sigma(p,x)=\min\{|F|:F\subseteq[1,x],\ \nexists\varnothing\ne S\subseteq[1,x]\setminus F\text{ with }\sum_{n\in S}n^{-1}=0\text{ in }\F_p\}.
\]
The largest prime factor is $P^+(n)$, with $P^+(1)=1$. The Dickman function $\rho$ is one on $[0,1]$, is continuous on $[0,\infty)$, and obeys $v\rho'(v)=-\rho(v-1)$ for $v>1$. It is positive, strictly decreasing for $v>1$, and tends to zero. In particular $1-\rho(v)=\log v$ for $1\le v\le2$. Write
\[
 f(v)=1-\rho(v),\qquad \mathcal C(a)=\int_0^\infty(a-f(v))_+\,dv\quad(0<a<1),
\]
where $t_+=\max(t,0)$. The integral is finite.
\begin{theorem}[Local blocking threshold]\label{thm:local}
For fixed $v>0$ and $x=\fl{(\log p)^v}$,
\begin{equation}\label{eq:sigma}
 \sigma(p,x)=(1-\rho(v)+o(1))x.
\end{equation}
For $v>1$ and fixed $0<\epsilon<1-\rho(v)$, suppose $F\subseteq[1,x]$ has $|F|\le(1-\rho(v)-\epsilon)x$. Then there is a common pool $C\subseteq[c_\epsilon x,x]\setminus F$ of size $O_{v,\epsilon}(x/(\log x)^{1/20})$ whose reciprocal subset sums represent every residue modulo $p$. The zero residue has a nonempty representative. For fixed $v<1$, one has $\sigma(p,x)=0$ eventually.
\end{theorem}
\begin{corollary}[Local stability]\label{cor:stab}
If $U\subseteq[1,x]$ is zero-sum-free for modular inverse sums and $|U|\ge(\rho(v)-o(1))x$, then
\[
 |U\triangle\{n\le x:P^+(n)\le\log p\}|=o(x).
\]
\end{corollary}
A recent preprint of Howe, Huffman, Kohlmeyer and Kruer \cite[Lemma 3.3]{HHKK} states a uniform sparsity bound for nonsmooth elements in inverse-zero-free sets, for general moduli. In the prime case that bound, summed over dyadic intervals and combined with the elementary smooth-number construction below, implies the limiting deletion fraction and local stability above. We do not use that preprint as an input: our argument also supplies a sparse common pool for all residues, which is needed in the global converse.

This stability conclusion is at the scale $x$, not a characterization of exact finite maximizers. For $x\asymp\log p$, the relative deletion proportion tends to zero; the first nonempty zero sum at that scale is a different question, discussed in Section~\ref{sec:entropy}.

Let $E(N)$ be the maximum size of a subset of $[1,N]$ containing no subset with reciprocal sum one, and let $h(N)=N-E(N)$ be the corresponding minimum deletion number. Erd\H{o}s and Graham \cite{EG} posed the extremal question (Problem 300 in the current index). Croot \cite{Croot} disproved their conjecture that $E(N)\sim N$, and Liu and Sawhney \cite[Theorem 1.3 in arXiv v1]{LS} proved $E(N)=(1-e^{-1}+o(1))N$. Our aim is to determine the matching second-order term. Set
\[
 L=\log N,\qquad \lambda=\log L,\qquad \delta_N=\lambda/L,\qquad a=2/e.
\]
\begin{theorem}[Second-order unit-sum-free asymptotics]\label{thm:global}
The matching second-order formula is
\begin{equation}\label{eq:global}
 E(N)=(1-e^{-1})N+\mathcal C(2/e)\,N\delta_N+o(N\delta_N).
\end{equation}
In particular the coefficient is determined by the unique $v_*>1$ with $\rho(v_*)=1-2/e$:
\[
 \mathcal C(2/e)=\int_0^{v_*}(2/e-1+\rho(v))\,dv.
\]
For reference, $v_*=2.091155468101753\ldots$ and $\mathcal C(2/e)\approx1.0871215914020186$.
Any sequence of unit-sum-free sets of cardinality $(1-e^{-1}+o(1))N$ differs by $o(N)$ points from $(N/e,N]\cap\N$.
\end{theorem}
The lower bound on $E(N)$ in \eqref{eq:global} is elementary once the smooth-number asymptotic is known; it is proved separately in Section~\ref{sec:attack}. The matching upper bound is new relative to the earlier one-sided note on this problem and is the purpose of Sections~\ref{sec:globalstab}--\ref{sec:converse}. In particular the coefficient $2/e$ is strictly greater than $\log 2$, so the cost profile cannot be truncated to $\log v$ for $v\le2$ and a constant thereafter. We must use the full Dickman function. The proof is based on a scalar version of the arithmetic phase-transition method, with all required completion estimates reproduced here. For the numerical evaluation, $\rho(2)=1-\log 2>1-2/e$ and $\rho(v)=1-\log v+\int_2^v\log(t-1)\,dt/t$ on $[2,3]$. Using $\log(t-1)\le t-2$ and $t\ge2$ gives $\rho(3)\le 1-\log 3+1/4<1-2/e$. Thus $2<v_*<3$. Integration by parts using $v\rho'(v)=-\rho(v-1)$ yields
\begin{equation}\label{eq:constant-eval}
 \mathcal C(2/e)=\int_0^{v_*-1}\rho(t)\,dt
 =2(v_*-1)-(v_*-1)\log(v_*-1)-1.
\end{equation}
A rational interval check, supplied in the accompanying calculation, uses the series for $\log t$ and $e$, and the expansion of $\log(1+s)/(2+s)$ for $0\le s<1$. This gives the displayed numerical values without affecting the proof of the asymptotic formula. No claim of priority over all other unpublished work is made.

\section{Arithmetic estimates and an exact completion lemma}\label{sec:completion}
We use the following standard prime estimates (with $t\to\infty$):
\begin{gather}\label{eq:prime}
 \log\lcm(1,\ldots,\fl t)\ll t,\qquad
 \sum_{p\le t}p^{-1}=\log\log t+c_M+O(1/\log t),\qquad
 \pi(t)\ll t/\log t,\\
 \sum_{n\le t}(3/2)^{\Omega(n)}\ll t(\log(2t))^{1/2},\qquad
 \sum_{p^j>y,\ j\ge2}p^{-j}\ll y^{-1/2}.\label{eq:moment}
\end{gather}
Here $\Omega$ counts prime factors with multiplicity. The moment bound follows by writing $(3/2)^{\Omega}$ as $1*g$ with nonnegative multiplicative $g(p^j)=\frac12(3/2)^{j-1}$, then applying Mertens' estimate to $\prod_{p\le t}(1+\sum_{j\ge1}g(p^j)/p^j)$. For the last bound split at $p=\sqrt y$: below it the geometric tail for each prime is $O(1/y)$; above it sum $O(p^{-2})$ over all integers. The fixed-parameter smooth-number estimate, in the uniform form of \cite[Theorem 1.1]{HT}, is
\begin{equation}\label{eq:HT}
 \Psi(t,y):=\#\{n\le t:P^+(n)\le y\}=(\rho(\log t/\log y)+o(1))t
\end{equation}
for $y,t\to\infty$ with the ratio in a fixed compact subset of $(0,\infty)$; the case $y\ge t$ is immediate. The bound is uniform for bounded $\log t/\log y\ge1$. We also use the standard upper-bound sieve (e.g. \cite[Lemma 2.4, arXiv v1]{LS}): the count of integers in $[1,t]$ avoiding all primes in a set $\mathcal P$ below $\exp(\log t/\sqrt{\log\log t})$ is $\ll t\prod_{p\in\mathcal P}(1-1/p)$, with an absolute constant. Only the two widely separated scales below require this input.

For a finite pool $P$ let $Q=\lcm(P)$, and say a power $s$ appears if it is a prime power dividing some element of $P$. We use two regimes with $X\to\infty$, $l=\log X$:
\begin{description}[leftmargin=1.5em]
\item[Fine regime.] $m=X/l^3$, $Y=X/l^B$ for a sufficiently large fixed $B$. The pool lies in $[m,X]$, has $|P|\ge c_0X$, and $|P\cap s\N|\ge\eta X/s$ for every appearing power, where $c_0,\eta>0$ are fixed.
\item[Coarse regime.] $m=X/l^{1/100}$, $Y=Xe^{-12l^{9/10}}$, $P\subseteq[m,X]$, $|P|\ge Xl^{-3/50}$, and $|P\cap s\N|\ge l^{-7/100}X/s$ for every appearing power.
\end{description}
In both regimes all prime-power divisors are at most $Y$ and $\Omega(n)\le20\log l$ for each $n\in P$. Thus $\log Q\ll Y$. The following lemma is a scalar specialization of the synchronized-carrier argument; the proof is included to avoid assuming any precise-cardinality or finer-scale external grid theorem.
\begin{lemma}[Synchronized carriers]\label{lem:carrier}
For any appearing power $s$, after removing $o(X/s)$ of its multiples in the fine regime or $o(l^{-7/100}X/s)$ in the coarse regime, the remaining $s$-multiples contain a fiber $d_s U_s$ with $s\mid d_s$, $U_s\subseteq[1,z_s]$, $z_s=X/d_s$. There are fixed constants $\nu,J,d,\kappa>0$ in the fine regime such that
\[
 l^{d\nu}\le z_s\le l^{3+dJ},\qquad |U_s|\ge\kappa z_s.
\]
In the coarse regime one can ensure
\[
 e^{l^{7/10}}\le z_s\le l^{1/100}e^{l^{9/10}},\qquad |U_s|\gg l^{-27/100}z_s.
\]
In each regime any two such fibers have common primes dividing some member of each of their cofactor sets $U_s$, with product exceeding $X$. All statements are uniform for the indicated small deletions; the fine constant $B$ is chosen sufficiently large after $d,J,\nu$.
\end{lemma}
\begin{proof}
Let $t=X/s$, and consider the surviving cofactor set $T\subseteq[1,t]$. For any $y$ let $k_y=\prod_{p\le y}p^{v_p(k)}$. The sum of $\log k_y$ over $k\le t$ is $\ll t\log y$, by summing valuations and using the prime estimates. In the fine regime take $y=l^d$ with $d\ge1$. For $t\ge y^3$, if $\mathcal P$ consists of any subcollection of primes up to $y$ with reciprocal sum $w$, elementary expansion and counting multiples give
\begin{equation}\label{eq:variance}
 \sum_{k\le t}\left(\sum_{p\in\mathcal P}\ind_{p\mid k}-w\right)^2\le tw+2w|\mathcal P|\le 2tw
\end{equation}
for large $t$ (the last inequality also holds whenever $2|\mathcal P|\le t$). Indeed the off-diagonal count is at most $t/(pp')$, the diagonal count at most $t/p$, and the first-moment floor errors cost at most $2w|\mathcal P|$. Choose $\nu>0$ small enough that the reciprocal sum on $[y^\nu,y]$ is larger than $16/\eta$; its limit is $\log(1/\nu)$. By \eqref{eq:variance}, fewer than $(\eta/8)t$ integers can avoid all these primes. Choose a fixed $J$ large enough, using the logarithmic moment, that at most $(\eta/8)t$ have $k_y>y^J$. A fixed positive fraction of $t$ remains in $T$ with $y^\nu\le k_y\le y^J$, since $|T|\ge(\eta-o(1))t$.

Partition these cofactors by their unique $y$-rough part $j=k/k_y$. A nonempty fiber has $z=t/j$ between $y^\nu$ and $l^3y^J$, since $k\ge (m/X)t$. The number of $y$-smooth integers up to $z$ is at least $c_J z$ uniformly in this range, independently of $d\ge1$, by \eqref{eq:HT} since $\log z/\log y\le J+3$ (and the case $z\le y$ is trivial). The full smooth fibers for distinct rough parts are disjoint in $[1,t]$, hence $\sum_j z_j\ll_J t$. At least one surviving fiber has density $\kappa>0$ depending only on $\eta,J,\nu$. Take $d_s=sj$. This order of choosing constants makes $\kappa$ independent of the later choice of $d$.

In the coarse regime $t\ge e^{12l^{9/10}}$. Take $y=e^{l^{4/5}}$. The upper-bound sieve and Mertens show that $O(tl^{-1/10})$ integers lack every prime in $[e^{l^{7/10}},y]$; this is within the sieve range because $\log t\ge12l^{9/10}$. The logarithmic moment removes another $O(tl^{-1/10})$ integers with $k_y>e^{l^{9/10}}$. These losses are $o(tl^{-7/100})$. The same rough-part partition yields the asserted interval of $z$ values. The sum of $1/j$ over $y$-rough parts $j\le t$ is bounded above by $\prod_{y<p\le t}(1-1/p)^{-1}\ll l^{1/5}$. Thus $\sum_j z_j\ll tl^{1/5}$ and a fiber has density $\gg l^{-7/100-1/5}$.

For fine synchronization use primes in $[l^2,l^{d\nu/4}]$. Applied to a cofactor set of density at least $\kappa$, \eqref{eq:variance} implies that the reciprocal sum of the primes it misses is at most $2/\kappa$: indeed at least $\kappa z_s$ terms in the square sum equal $w^2$, and these primes are at most $z_s^{1/4}$. Choose $d$ large enough that the total reciprocal sum, tending to $\log(d\nu/8)$, exceeds $4/\kappa+2$. Then the common primes for two fibers have reciprocal sum at least one for large $X$, and each is at least $l^2$. Their product exceeds $X$. Now choose $B>3d$ to ensure $t\ge y^3$ throughout.

For coarse synchronization use primes in $[e^{l^{1/20}},e^{l^{3/5}}]$. The upper-bound sieve applies since $z_s\ge e^{l^{7/10}}$: its logarithmic cutoff is at least $l^{7/10}/\sqrt{\log\log z_s}$, which exceeds $l^{3/5}$ for large $X$. If a set of density $\gg l^{-27/100}$ misses primes of reciprocal sum $w$, the sieve gives $l^{-27/100}\ll e^{-w}$; thus $w\le(27/100)\log l+O(1)$. The total reciprocal sum is $(11/20)\log l+o(1)$, so two fibers have common prime reciprocal sum at least $(1/100)\log l-O(1)$. Since the primes are all at least $e^{l^{1/20}}$, their product exceeds $X$. This proves the lemma in both regimes.
\end{proof}

\begin{lemma}[Scalar exact completion]\label{lem:completion}
In either regime, if $u\in Q^{-1}\Z$ and
\[
 l^{-4}\le u/R(P)\le1-l^{-4},
\]
then there is a subset of $P$ of reciprocal sum $u$. More precisely, for independent Bernoulli variables $X_n$ of the common parameter $u/R(P)$, with $Z=\sum_{n\in P}X_n/n$, one has
\begin{equation}\label{eq:llt}
 \Prob(Z=u)\sim\frac{1}{Q\sqrt{2\pi\Var Z}}.
\end{equation}
In the fine regime $B$ is fixed sufficiently large in terms of $c_0,\eta$ only. The bounds are uniform in $P,u$ satisfying the conditions.
\end{lemma}
\begin{proof}
Write $e(t)=e^{2\pi it}$ and $\|t\|=\dist(t,\Z)$. The centered characteristic function is $\phi(\xi)=\E e(\xi(Z-u))$. The Bernoulli product estimate gives
\begin{equation}\label{eq:phi}
 |\phi(\xi)|\le\exp(-c l^{-4}\sum_{n\in P}\|\xi/n\|^2).
\end{equation}
In the fine regime choose $w>3+dJ+2$, then put $W=X/l^w$ and $T_*=l^{2w+10}$; increase $B$ so $B>2w+12$ as well as $B>3d$. In the coarse regime put $W=Xe^{-2l^{9/10}}$, $T_*=e^{5l^{9/10}}$. In either case every carrier in Lemma~\ref{lem:carrier} has $d_s>W$, and $T_*$ is negligible relative to the minimum allowed size of a power fiber.

At a frequency $\xi\in[-Q/2,Q/2]$, call an appearing power bad if at least $T_*$ of its multiples in $P$ have distance from $\xi$ to their own multiples at least $W/2$. If there are $j$ bad powers, at least $jT_* /(20\log l)$ distinct integers witness badness, since each is divisible by at most $20\log l$ prime powers. Each witness has $\|\xi/n\|\ge W/(2X)$. By \eqref{eq:phi} the modulus is then bounded by
\[
 \exp(-c jT_* l^{-4}W^2/(X^2\log l))\le X^{-20j}
\]
for large $X$. The exponent is at least of order $jl^6/\log l$ in the fine regime and at least $cj e^{l^{9/10}}/(l^4\log l)$ in the coarse regime. Both dominate $20j\log X$ uniformly.

For a good power remove its fewer than $T_*$ witnesses. Lemma~\ref{lem:carrier} gives a fiber $d_s U_s$. For each member of the fiber there is a multiple within $W/2$ of $\xi$. Since all such multiples are themselves multiples of $d_s>W$, they must equal one integer $h_s$. Each common prime of two cofactor fibers divides the difference of their corresponding integers. Their product exceeds $X>W$, hence all the $h_s$ agree. Thus $\xi$ lies within $W/2$ of a multiple of the lcm $Q'$ of the good powers (take $Q'=1$ if there are none). In a period of length $Q$ the measure of these frequencies is at most $(W+1)Q/Q'$, and $Q/Q'\le X^j$, since all the missing prime-power contributions can be bounded by the product of the bad powers. There are at most $X^j$ choices of a set of $j$ bad powers. Consequently the integral over $j\ge1$ is $O(\sum_{j\ge1}X^{1-18j})$.

When $j=0$, the frequency lies within $W/2$ of zero modulo $Q$. On the chosen period this is $|\xi|\le W/2$. Since $W/m=o(1)$ the phases are unwrapped here. Write $V=\Var Z$. We have $V\gg |P|/(l^4X^2)$ and $V\le X/m^2$. On $|\xi|\le m^{3/5}$ the centered Bernoulli expansion gives $\phi(\xi)=e^{-2\pi^2 V\xi^2}(1+o(1))$ uniformly: the total cubic error is $O(Xm^{-6/5})=o(1)$. This interval lies inside $[-Q/2,Q/2]$ since $Q\ge\max P\ge |P|$, and inside the central $W/2$ interval for large $X$. Even if some such frequencies are classified as bad, the product bound above controls their contribution; in fact each is good because its distance from zero is less than $W/2$. On $m^{3/5}\le|\xi|\le W/2$ the unwrapped bound gives $|\phi(\xi)|\le\exp(-c l^{-4}|P|\xi^2/X^2)$. At the lower endpoint its exponent in magnitude is $\gg X^{1/5}l^{-38/5}$ in the fine regime and $\gg X^{1/5}l^{-4-3/50-3/250}$ in the coarse regime. Since $W\le X$, its integral is superpolynomially small. The same estimate controls the Gaussian tails. The full Gaussian integral is $1/\sqrt{2\pi V}\gg m/\sqrt X$, hence the preceding absolute errors are negligible compared with it. Continuous inversion on the actual lattice $Q^{-1}\Z$, using that $Qu\in\Z$, yields \eqref{eq:llt} by integrating $\phi$ over one period and dividing by $Q$. In particular the probability is positive.
\end{proof}

\section{Pruned grids and local Dickman laws}\label{sec:local}
\begin{lemma}[Pruned rational grid]\label{lem:grid}
Fix $0<c\le1$ and $c'>0$. Let $A_0\subseteq[cX,X]$ have size at least $c'X(\log X)^{-1/20}$. One can remove $o(X(\log X)^{-1/20})$ elements to obtain $A$, such that, with $Q=\lcm(A)$, every $u\in Q^{-1}\Z$ in the interval
\begin{equation}\label{eq:grid}
 R(A)/\log X\le u\le R(A)/(1+1/\log X)
\end{equation}
is a reciprocal subset sum of $A$. In particular its central third of grid points is filled.
\end{lemma}
\begin{proof}
Write $l=\log X$. Remove integers having a prime-power divisor above $Xe^{-12l^{9/10}}$ or $\Omega(n)>20\log l$. By \eqref{eq:prime}--\eqref{eq:moment} this costs $O(Xl^{-1/10})$. Repeatedly remove all current multiples of an appearing power $s$ when fewer than $l^{-7/100}X/s$ survive. Each power triggers at most once. The total cost is $O(Xl^{-7/100}\log l)=o(Xl^{-1/20})$, by summing reciprocals of all prime powers. The final set has size at least $(c'/2)Xl^{-1/20}\ge Xl^{-3/50}$ for large $X$. It lies above $X/l^{1/100}$ eventually, and satisfies all the coarse hypotheses. For a target in \eqref{eq:grid}, its normalized mass lies in $[l^{-4},1-l^{-4}]$. Lemma~\ref{lem:completion} gives the representation.
\end{proof}
The pruning and scalar inversion are an alternative to applying the more general Proposition 5.2 of Liu--Sawhney \cite{LS}. We include them so that the later fine completion step has a common proof, rather than assuming a finer error estimate from their fixed-scale statement.

\begin{lemma}[Sparse pool for modular repair]\label{lem:repair}
Fix $\epsilon>0$. If $U\subseteq[1,X]$ has size at least $\epsilon X$, and each member has a prime divisor exceeding $z\ge2$, there exists $C\subseteq U\cap[c_\epsilon X,X]$ with
\[
 |C|\asymp X(\log X)^{-1/20},\quad R(C)\asymp_\epsilon(\log X)^{-1/20},\quad
 \log\lcm(C)\gg z\log z\,(\log X)^{-1/20}.
\]
All grid points of the central third of $[0,R(C)]$ are filled. If $p>X$ is prime and $R(C)\lcm(C)/p\to\infty$, then the inverse subset sums of $C$ cover all residues modulo $p$, with a nonempty representative for zero.
\end{lemma}
\begin{proof}
Discard denominators below $\epsilon X/4$ and choose $\fl{X(\log X)^{-1/20}}$ of the remaining integers. Apply Lemma~\ref{lem:grid}, retaining the asserted order of size and mass. Each prime above $z$ divides at most $X/z$ of the selected integers. Choosing one such prime factor from each integer proves that the lcm contains at least $|C|z/X$ distinct primes above $z$, yielding the logarithmic bound without any assumption about multiple large factors. The consecutive grid numerators in the positive central third contain a complete residue system modulo $p$ under the ratio hypothesis. The denominator $\lcm(C)$ is coprime to $p$, so the represented sums span every residue. Positivity ensures nonemptiness even for zero.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:local}]
Put $L_p=\log p$ and $y=cL_p$ for an absolute constant $c>0$ sufficiently small. Keep only integers whose prime-power divisors are all at most $y$. Their lcm divides $Q_0=\lcm(1,\ldots,\fl y)$. By \eqref{eq:prime}, $Q_0 H_x<p$ for large $p$, where $H_x=\sum_{n\le x}1/n$. Every nonempty sum has a positive numerator at most $Q_0H_x$, so it cannot vanish modulo $p$. The retained set differs from the $y$-smooth integers by at most $O(x/\sqrt y)=o(x)$, by the prime-power tail in \eqref{eq:moment}. Equation~\eqref{eq:HT} gives its size as $(\rho(v)+o(1))x$. For fixed $v<1$ all denominators are already below $y$ eventually. This gives the upper bound and the exact assertion below exponent one.
\end{proof}
\begin{proof}[Proof of the lower bound and coverage]
The lower bound for $v\le1$ is trivial. For $v>1$ put $L_p=\log p$ and $z=L_p$. If $|F|\le(f(v)-\epsilon)x$, the smooth-number estimate implies that at least $(\epsilon/2)x$ survivors have a prime factor above $z$ for all sufficiently large $p$. Apply Lemma~\ref{lem:repair} with $X=x$ to these survivors. Its sparse pool satisfies
\[
 \log\lcm(C)\gg_\epsilon\frac{L_p\log L_p}{(\log x)^{1/20}}
 \gg_{v,\epsilon}L_p(\log L_p)^{19/20},
 \qquad |\log R(C)|=O_{\epsilon}(\log\log x).
\]
Thus $R(C)\lcm(C)/p\to\infty$ and its positive grid spans all residues, with a nonempty representative for zero. This proves the pool property and the lower bound since $\epsilon$ is arbitrary.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:stab}]
A zero-sum-free set $U$ has only $o(x)$ elements with a prime factor above $\log p$. Otherwise a positive-density subsequence of those elements alone supplies a sparse modular pool by Lemma~\ref{lem:repair}, with the preceding logarithmic lcm estimate. For $v\le1$ there are no such elements. Its cardinality hypothesis and the asymptotic cardinality of the $(\log p)$-smooth set imply that only $o(x)$ smooth integers are missing. This gives the stated symmetric difference.
\end{proof}
\begin{remark}[Uniformity on bounded exponent intervals]\label{rem:uniform}
The estimates for the Dickman profile are uniform when $v$ ranges in any fixed compact interval of positive exponents. To see this, the upper-bound construction uses uniform \eqref{eq:HT}; for the lower bound it is enough to consider exponents with $f(v)\ge\epsilon$. The argument with $z=\log p$ works uniformly there: the smooth-number estimate is uniform and $\log x\ll\log_2p$, so the lcm margin $\gg_\epsilon (\log p)(\log_2p)^{19/20}$ holds uniformly for $v$ in the given compact interval. Near exponent one the desired error follows directly from the upper bound and nonnegativity. This uniformity will be used for the large-prime blocks below.
\end{remark}

\section{The elementary second-order lower bound}\label{sec:attack}
Retain $L,\lambda,\delta_N,a$ from Section~\ref{sec:main} and write $\delta=\delta_N$ in this and the following sections. For a fixed $B>0$ set $v_p=\log(N/p)/\lambda$ for primes $p>N/L^B$. We shall use the scale integration rule
\begin{equation}\label{eq:integral}
 \sum_{N/L^B<p\le N}\frac{g(v_p)}p=\delta\int_0^B g(v)\,dv+o(\delta)
\end{equation}
for each fixed continuous $g$ on $[0,B]$, or an interval indicator. For an interval $[b_1,b_2]$ this follows from Mertens' theorem by taking the difference of $\log\log(N/L^{b_i})$, which equals $(b_2-b_1)\lambda/L+O_B(\lambda^2/L^2)$ with the appropriate order of the endpoints. The prime harmonic error is $O(1/L)=o(\delta)$ and endpoint primes cost $o(\delta)$. Finite partitions and uniform approximation prove the continuous case. In sums of the form $\sum_{p>N/L^B}\fl{N/p}g(v_p)$, the floor error is $O_g(\pi(N))=o(N\delta)$.

\begin{proposition}[Explicit deletion construction]\label{prop:attack}
For every fixed $V>1$ there is a unit-sum-free set of size at least
\[
 (1-e^{-1})N+N\delta\int_0^V(2/e-f(v))\,dv+o(N\delta).
\]
In particular the lower bound in Theorem~\ref{thm:global} holds with coefficient $\mathcal C(2/e)$, without using any of the completion lemmas.
\end{proposition}
\begin{proof}
For every prime $p>N/L^V$ delete all $pm\le N$ for which the cofactor $m$ has a prime-power divisor exceeding $cL$, with a sufficiently small fixed $c>0$. Call this actual deletion set $F_V$, and let $V_p^{\rm all}$ denote the union of all full multiple classes of the attacked primes. These classes are disjoint for large $N$, since $p>\sqrt N$. Any subset of the surviving integers of reciprocal sum one would have to avoid the entire union $V_p^{\rm all}$: multiplying its equation by a given $p$ and reducing modulo $p$ forces the sum of the inverses of its used cofactors to be zero. All retained cofactors divide $Q_0=\lcm(1,\ldots,\fl{cL})$, and a nonempty cofactor sum has positive numerator at most $Q_0H_{\fl{L^V}}<p$ by \eqref{eq:prime}, so zero modulo $p$ is impossible.

For $p>N/L^V$, the excluded fraction among its $\fl{N/p}$ cofactors is $f(v_p)+o(1)$ uniformly when $v_p$ stays in any fixed compact interval of positive exponents. This follows from \eqref{eq:HT}, since $\log(cL)=\lambda+O(1)$ and the higher prime-power tail costs $o(1)$ in relative count. For $v_p\le1/2$ the cofactor bound is less than $cL$ for large $N$, so nothing is excluded. Uniform continuity and the floor estimate therefore give, by \eqref{eq:integral},
\begin{equation}\label{eq:attackcost}
 |F_V|=N\delta\int_0^V f(v)\,dv+o(N\delta).
\end{equation}
For each prefix $[1,t]\subseteq[1,N]$, summing the prime multiple counts gives uniformly $|V_p^{\rm all}\cap[1,t]|=V\delta t+o(N\delta)$, with the error from floors $O(\pi(N))$. Write $d=1-V\delta$. Thus the effective set outside the entire attacked union has counting function $dt+o(N\delta)$, uniformly in $t$. By partial summation the reciprocal mass of effective denominators in $(tN,N]$ for $t$ in a fixed neighborhood of $1/e$ is $d\log(1/t)+o(\delta)$, uniformly. Delete its initial segment up to $N\exp(-1/d)+o(N\delta)$, taking a positive displacement $o(N\delta)$ sufficient to ensure that the mass of the remaining effective denominators is strictly less than one. This is possible since the mass derivative in $t$ is bounded away from zero in magnitude, and the uniform error is $o(\delta)$. These additional actual deletions lie outside the attacked union and cost
\[
 dN e^{-1/d}+o(N\delta)=N/e-(2/e)VN\delta+o(N\delta).
\]
Any exact unit sum would have to lie entirely in the remaining effective set, whose total reciprocal mass is less than one. Combining its cost with \eqref{eq:attackcost} proves the claimed construction. The integrand $a-f(v)$ is strictly positive up to $v_*$ and negative afterwards, so the best fixed $V$ is $v_*$, giving $\mathcal C(a)$. This is strictly beyond two since $a=2/e>\log2=f(2)$.
\end{proof}

\section{First-order stability of minimum transversals}\label{sec:globalstab}
Call $F\subseteq[1,N]$ a transversal if its complement contains no unit sum. For the converse we need control of the location of a near-minimal transversal, not merely its cardinality. We first give a scalar coarse argument recovering first-order stability. It uses no fine approximation and also supplies the first-order cardinality threshold.
\begin{lemma}[Initial-segment stability]\label{lem:globalstab}
If $F$ is a transversal with $|F|=(e^{-1}+o(1))N$, then
\[
 |F\triangle[1,\fl{N/e}]|=o(N).
\]
Moreover any transversal has $|F|\ge(e^{-1}-o(1))N$.
\end{lemma}
\begin{proof}
For the second claim, if $|F|\le (e^{-1}-\epsilon)N$ for fixed $\epsilon>0$ on an infinite subsequence, discard all remaining integers below $cN$ with $0<c<\epsilon/2$. The total reciprocal mass of the surviving set is at least the tail harmonic mass obtained by removing the smallest $|F|+\lceil cN\rceil$ integers; hence it exceeds one by a fixed margin. It has positive density and lies in $[cN,N]$. Lemma~\ref{lem:grid} removes $o(N)$ additional points, with reciprocal mass loss $o(1)$. On the resulting pool $A$ the target one is on the actual rational grid (it is an integer), and $R(A)>1+\epsilon'$ for some fixed $\epsilon'>0$, while $R(A)=O_c(1)$. Thus one satisfies \eqref{eq:grid}, a contradiction. The opposite first-order bound follows from the elementary tail attack (delete $\fl{N/e}+o(N)$ smallest integers so that the remaining mass is strictly less than one); it is also the classical Liu--Sawhney theorem.

For stability put $h=|F|$. If $|F\triangle[1,h]|/2\ge\kappa N$ for a fixed $\kappa>0$ on a subsequence, let $F'=F\cup[1,\fl{cN}]$, $h'=|F'|$. By the triangle inequality, the displacement $d'=|F'\triangle[1,h']|/2$ is at least $(\kappa-c)N$. Relative to the upper tail $[h'+1,N]$, the survivor set $[1,N]\setminus F'$ restores $d'$ smaller denominators and removes $d'$ larger denominators. By monotonicity of reciprocals, the minimum possible increase of mass is
\[
 \sum_{i=1}^{d'}\left(\frac1{h'-i+1}-\frac1{h'+i}\right)
 \ge \frac{(d')^2}{N^2}.
\]
Thus its mass is at least $\log(N/h')+(\kappa-c)^2+o(1)$. Since $h'/N\le e^{-1}+c+o(1)$, taking $c>0$ sufficiently small in terms of $\kappa$ makes this exceed one by a fixed positive margin. The same coarse grid pruning supplies an exact unit sum, a contradiction. Therefore $|F\triangle[1,h]|=o(N)$, and $h=N/e+o(N)$ gives the lemma.
\end{proof}

\section{A matching global converse}\label{sec:converse}
We prove that every minimum transversal has
\begin{equation}\label{eq:lowerh}
 h(N)\ge N/e-\mathcal C(a)N\delta-o(N\delta).
\end{equation}
We give the proof in detail because a local Dickman law alone does not imply this estimate. The essential step is to make the total cost of arithmetic repairs smaller than the second-order scale while keeping a healthy global rational grid.

Let $F$ be a minimum transversal, $h=|F|$, and $F_0=[1,\fl{N/e}]$. By Lemma~\ref{lem:globalstab} and the elementary tail attack, $h=N/e+o(N)$ and $|F\triangle F_0|=o(N)$. Fix $\eta>0$ small, with $\eta<(1-a)/4$. Choose the fine-regime constant $B$ in Lemma~\ref{lem:completion} for density bound $c_0=(1-e^{-1})/2$ and local bound $\eta/3$, also taking $B>v_*+1$ and $B>4$. All these choices precede the later choices of the small repair parameters. Put $Y=N/L^B$ and call primes $p>Y$ large; their full multiple classes are pairwise disjoint. Denote their union in $[1,N]$ by $V_{\rm all}$. By \eqref{eq:integral}, $|V_{\rm all}|=O_B(N\delta)$.

\subsection{Marking damaged powers at the small scale}
Define $E_0$ to be the integers below $N/L^3$, those divisible by a prime power $p^j>Y$ with $j\ge2$, and those with $\Omega(n)>20\lambda$. Equations~\eqref{eq:prime}--\eqref{eq:moment} imply
\begin{equation}\label{eq:E0}
 |E_0|=o(N\delta).
\end{equation}
In particular the higher-power contribution is $O(NY^{-1/2})$ and the multiplicity contribution is $O(NL^{1/2-20\log(3/2)})$. Write
\[
 G=[1,N]\setminus(F\cup E_0\cup V_{\rm all}).
\]
Mark each prime power $s\le Y$ for which $|G\cap s\N|<\eta N/s$, including powers absent from $G$. For each base prime retain just its least marked power. The resulting set $\mathcal B$ is pairwise coprime. Put
\[
 T=\sum_{s\in\mathcal B}1/s,\qquad
 V_s=\bigcup_{s\in\mathcal B}(s\N\cap[1,N]),\qquad P=G\setminus V_s.
\]
Here $T$ denotes a scalar sum, and the subscript $s$ on $V_s$ stands for the small-power scale, not a single member of $\mathcal B$.

\begin{lemma}[Small-power health and cost]\label{lem:small}
The marked powers satisfy $T=o(1)$. Every prime power $q\le Y$ not divisible by any $s\in\mathcal B$ occurs in $P$, with
\begin{equation}\label{eq:health}
 |P\cap q\N|\ge\eta N/(3q).
\end{equation}
The actual lcm $Q=\lcm(P)$ contains every such power. Moreover
\begin{equation}\label{eq:smallcost}
 |F\cap V_s|\ge(1-\eta-o(1))NT-o(N\delta).
\end{equation}
\end{lemma}
\begin{proof}
The initial template $F_0$ leaves at least $(1-e^{-1})N/s-O(1)$ multiples of $s$ outside itself. For $s\le Y$ the floor error is $O(L^{-B}N/s)$. The count of multiples of $s$ that lie also in large-prime pools is at most
\[
 \sum_{p>Y}\fl{N/(ps)}\ll_B (N/s)\delta,
\]
because all such primes are coprime to $s$. To mark $s$ one must therefore lose at least $(1-e^{-1}-\eta-o(1))N/s$ multiples to $(F\setminus F_0)\cup E_0$. Summing over $s\in\mathcal B$ is safe if incidences are counted with multiplicity. For $g(n)=\sum_{s\in\mathcal B}\ind_{s\mid n}$, pairwise coprimality gives
\[
 \sum_{n\le N}g(n)^2\le N(T+T^2).
\]
Cauchy--Schwarz bounds the total incidences in $(F\setminus F_0)\cup E_0$ by $\sqrt{o(N)\,N(T+T^2)}$. Consequently, writing $M=|(F\setminus F_0)\cup E_0|=o(N)$, we have $cNT\le\sqrt{MN(T+T^2)}$ for a fixed $c>0$. If $T>0$, squaring and dividing by $N^2T$ yields $(c^2-M/N)T\le M/N$. Thus $T=o(1)$; no second-order bound on $T$ has yet been used. This argument does not assume pointwise negligible exceptional losses in every small-power class.

If $q$ is not divisible by a retained marked power, it was not marked, so $|G\cap q\N|\ge\eta N/q$. Removing the multiples of all other-base marked powers costs at most $(N/q)T$. A possible marked power of the same base prime is at least twice $q$, and has fewer than $\eta N/(2q)$ survivors in $G$. Removing these too leaves at least $(\eta/2-T)N/q\ge\eta N/(3q)$ for large $N$. This proves \eqref{eq:health}. In particular, as $N/q\ge L^B$, all these powers appear in the actual lcm.

The union $V_s$ has size $NT+O(NT^2+YT)$, by Bonferroni and $|\mathcal B|\le YT$. Its intersection with $G$ has at most $\eta NT$ elements. Its intersection with $V_{\rm all}$ has at most $O_B(NT\delta)$ elements, and the remaining exceptional count is at most $|E_0|$. Subtracting these counts from $|V_s|$ proves \eqref{eq:smallcost}, because $T=o(1)$ and \eqref{eq:E0} holds.
\end{proof}
The pool $P$ now meets the fine hypotheses of Lemma~\ref{lem:completion}: it has size $(1-e^{-1}+o(1))N$ since the additional exclusions are $o(N)$, its smallest denominator is at least $N/L^3$, all its powers are at most $Y$, its prime-factor multiplicities satisfy the imposed bound, and every appearing power satisfies \eqref{eq:health}. We use its actual lcm $Q$ throughout.

\subsection{Large-prime pools and sparse repair}\label{sec:repairglobal}
Fix small positive constants $\gamma,\epsilon$ with $1+\gamma<B$; these will eventually tend to zero with $B,\eta$ fixed. For each large prime $p$, put $x_p=\fl{N/p}$ and $z=L^{1+\gamma}$. Call the pool healthy if at least $\epsilon x_p$ cofactors $m\le x_p$ satisfy
\begin{equation}\label{eq:healthy}
 pm\notin F\cup E_0\cup V_s,\qquad P^+(m)>z.
\end{equation}
Let $\mathcal D$ be the set of failed large primes. In a healthy pool, Lemma~\ref{lem:repair} gives a reserve $C_p$ of size $O_\epsilon(x_p(\log x_p)^{-1/20})$ with cofactors at least $c_\epsilon x_p$. Indeed $x_p>z$, $p>x_p$, and
\[
 \log\lcm(C_p)\gg_\epsilon \frac{L^{1+\gamma}\log L}{(B\lambda)^{1/20}}\gg L
\]
with ratio tending to infinity, so it covers every residue modulo $p$. Given any subset of the allowed $p$-multiples outside this reserve, we may therefore add a subset of $pC_p$ to cancel its cofactor sum modulo $p$. Because distinct large primes have disjoint multiple classes, these repairs never reuse any denominator. The total reserve size and reciprocal mass satisfy
\begin{equation}\label{eq:repaircost}
 \sum_{p\ {\rm healthy}}|C_p|=O_{B,\epsilon}(N\delta\lambda^{-1/20})=o(N\delta),\qquad
 \sum_{p\ {\rm healthy}}R(pC_p)=o(\delta).
\end{equation}
For the first bound use $x_p>L^{1+\gamma}$ and $\sum_{p>Y}x_p=O_B(N\delta)$; for the second use $pm\ge c_\epsilon p x_p\gg_\epsilon N$ for each reserved denominator. These are cardinality and mass bounds simultaneously, not just bounds on the cost of one congruence.

For every cofactor of an allowed denominator $pm$ in a healthy pool, including those used in its reserve, all prime powers dividing $m$ are at most $L^B<Y$. None is divisible by a retained marked power: otherwise $pm\in V_s$, contrary to the definition of the allowed denominators. They consequently divide $Q$ by \eqref{eq:health}, hence $m\mid Q$. Also $p\nmid Q$. When the selected cofactors of a block are corrected to residue zero, the sum $Q\sum 1/m$ is an integer divisible by $p$. Dividing by $p$ shows that the reciprocal mass of the corrected block $pm$ belongs to $Q^{-1}\Z$. This lcm compatibility is crucial: coverage modulo $p$ by itself does not imply a usable exact rational remainder.

\subsection{The full Dickman ledger}\label{sec:ledger}
Define
\[
 V_p=\bigcup_{p\in\mathcal D}(p\N\cap[1,N]),\quad V=V_s\cup V_p,\quad
 \omega=T+\sum_{p\in\mathcal D}p^{-1},\quad d=1-\omega.
\]
Again $V_p$ denotes the union of failed pools. It is disjoint from the healthy reserves; $\omega=o(1)$ because $T=o(1)$ and the sum of the large-prime reciprocals is $O_B(\delta)$. We need two estimates, one for actual deletion costs and one for effective vertex counts.
\begin{lemma}[Cost and effective rank]\label{lem:ledger}
With all auxiliary constants fixed in the indicated order,
\begin{align}
 |F\cap(V_p\setminus V_s)|&\ge \sum_{p\in\mathcal D}\frac Np f(v_p)-O_B((\epsilon+\gamma)N\delta)-o(N\delta),\label{eq:failcost}\\
 |V\cap[1,t]|&=\omega t+o(N(T+\delta))\qquad(0\le t\le N),\label{eq:rank}
\end{align}
uniformly in $t$. In particular
\begin{equation}\label{eq:netcost}
 |F\cap V|-aN\omega\ge (1-\eta-a-o(1))NT
 -\mathcal C(a)N\delta-O_B((\epsilon+\gamma)N\delta)-o(N\delta).
\end{equation}
\end{lemma}
\begin{proof}
For each failed prime count all $m\le x_p$ with $P^+(m)>z$. The uniform smooth-number formula gives a count
\[
 x_p f(v_p/(1+\gamma))+o(x_p)
 \ge x_p\{f(v_p)-O_B(\gamma)-o(1)\}.
\]
Here $f$ is Lipschitz on fixed compact intervals (indeed $0\le f'(v)\le1$ for $v>1$), and for $x_p\le z$ the count is zero and $f(v_p)\le O(\gamma)+o(1)$, making the lower estimate automatic. The replacement of $\log x_p/\lambda$ by $v_p$ is uniform for the positive-count range, where $x_p$ tends to infinity; outside this range the same zero bound applies. Unlike a count based solely on primes greater than $\sqrt{x_p}$, this counts the union of all nonsmooth integers without assuming their large prime factors are unique. Since the pool has failed, fewer than $\epsilon x_p$ of those cofactors survive outside $F\cup E_0\cup V_s$. Summing over the disjoint large-prime classes, the losses attributable to $E_0$ are at most $o(N\delta)$, and those in $V_s$ at most $O_B(NT\delta)=o(N\delta)$. Floor errors contribute $O(\pi(N))=o(N\delta)$. This proves \eqref{eq:failcost} with a constant depending on fixed $B$.

For the rank count, the small-small overlaps are at most $O(NT^2)$, small-large overlaps at most $O_B(NT\delta)$, and large-large overlaps vanish. Floor errors in any prefix are bounded by $|\mathcal B|+\pi(N)\le YT+O(N/L)$. Since $T=o(1)$ and $Y/N=L^{-B}$, their sum is $o(N(T+\delta))$. This proves \eqref{eq:rank}. Finally, sum \eqref{eq:smallcost} and \eqref{eq:failcost}, then subtract $aN\omega$. The contribution from failed primes is at least
\[
 -N\sum_{p>Y}\frac{(a-f(v_p))_+}{p}
 =-N\delta\int_0^B(a-f(v))_+\,dv+o(N\delta).
\]
By the choice $B>v_*$ the integral is exactly $\mathcal C(a)$. Thus \eqref{eq:netcost} holds. In particular the coefficient of $NT$ is strictly positive: we will not replace an uncontrolled $o(NT)$ term by $o(N\delta)$.
\end{proof}

\subsection{Scalar capacity forcing}\label{sec:force}
Let $h'=|F\setminus V|$ and let $A$ be the effective surviving set after also excluding $E_0$ and every healthy reserve $pC_p$:
\[
 A=[1,N]\setminus\left(V\cup F\cup E_0\cup\bigcup_{p\ {\rm healthy}}pC_p\right).
\]
Its part supported on denominators with no large prime factor is exactly $P$. Its remaining denominators belong to healthy large-prime classes and lie outside the reserves. Let $A_p=A\cap p\N$ be this base part of a healthy class. Repair it by adding a subset of $pC_p$ to cancel the cofactor sum modulo $p$ (for an empty base part we may take the empty repair). Denote the disjoint union of corrected large-prime blocks by $C$. Section~\ref{sec:repairglobal} proves $QR(C)\in\Z$, and $C\cap P=\varnothing$. Also
\begin{equation}\label{eq:Cmass}
 R(C)\le \sum_{p>Y}\frac1p H_{\fl{N/p}}=O_B(\lambda\delta)=o(1).
\end{equation}
This bound applies even to small original cofactors; it does not rely on the proportional location of the base denominators. All elements of $P\cup C$ avoid the actual deletion set $F$.

If $R(A)>1+2L^{-3}$, then $u=1-R(C)>0$ is on $Q^{-1}\Z$, by \eqref{eq:Cmass} and lcm compatibility. Since the corrected blocks contain all the original large-prime part of $A$,
\[
 R(P)-u\ge R(A)-1>2L^{-3}.
\]
The harmonic bound $R(P)\le1+L$ and $u>1/2$ imply $u/R(P)\ge 1/(2(1+L))\ge L^{-4}$. Also $(R(P)-u)/R(P)>2L^{-3}/(1+L)\ge L^{-4}$ for large $N$. Thus both hypotheses of the fine completion lemma hold. The fine completion lemma supplies $S\subseteq P$ with $R(S)=u$. The disjoint set $S\cup C$ has reciprocal sum one and avoids $F$, contrary to transversality. Therefore any minimum transversal must satisfy
\begin{equation}\label{eq:necessary}
 R(A)\le1+2L^{-3}.
\end{equation}
The excess tolerance $2L^{-3}=o(\delta)$ is important: a fixed positive mass margin would not yield a sharp second-order bound.

We next convert \eqref{eq:necessary} into a sharp rank inequality. Before the actual deletions outside $V$, the effective set $[1,N]\setminus V$ has prefix count $dt+o(N(T+\delta))$ by \eqref{eq:rank}. The total additional exclusions from $E_0$ and the reserves are $o(N\delta)$ by \eqref{eq:E0} and \eqref{eq:repaircost}. Thus at most $k=h'+o(N\delta)$ effective vertices have been removed from it, where one may take the integer upper bound $k=h'+|E_0|+\sum|C_p|$. Here $h'=N/e+o(N)$, since $h=N/e+o(N)$ and $|V|=o(N)$. Among all choices of $k$ deletions the total remaining reciprocal mass is minimized by removing the smallest effective denominators. The cutoff of the $k$th effective rank is $t_0=k/d+o(N(T+\delta))$ by the uniform prefix estimate. In particular $t_0/N$ is bounded away from zero and one. Partial summation on $[t_0,N]$ converts the uniform count error to an $o(T+\delta)$ mass error; explicitly the error is at most a constant times the supremum of the prefix-count error divided by $N$. It follows that
\begin{equation}\label{eq:masslower}
 R(A)\ge d\log(dN/h')-o(T+\delta).
\end{equation}
Replacing $k$ by $h'$ here changes the right side by $o(\delta)$ since both are asymptotic to $N/e$. Combining \eqref{eq:necessary} and \eqref{eq:masslower} yields
\begin{equation}\label{eq:hprime}
 h'\ge dN\exp(-1/d)-o(N(T+\delta))
 = N/e-aN\omega-o(N(T+\delta)).
\end{equation}
Indeed $(1-\omega)\exp(-1/(1-\omega))=e^{-1}-(2/e)\omega+O(\omega^2)$ and $\omega=O_B(T+\delta)=o(1)$. Thus the quadratic remainder is $o(T+\delta)$, without requiring $T=O(\delta)$ in advance.

Finally, adding $|F\cap V|$ to \eqref{eq:hprime} and using \eqref{eq:netcost},
\[
 h\ge N/e-\mathcal C(a)N\delta+(1-\eta-a-o(1))NT
 -O_B((\epsilon+\gamma)N\delta)-o(N\delta).
\]
Since $1-\eta-a>0$, with $\eta,B,\epsilon,\gamma$ fixed all $o(NT)$ errors can be absorbed in this positive coefficient for sufficiently large $N$. In particular, dividing by $N\delta$ and dropping the nonnegative $NT$ term gives
\[
 \liminf_{N\to\infty}\frac{h(N)-N/e}{N\delta}\ge-\mathcal C(a)-C_B(\epsilon+\gamma).
\]
Only now let $\epsilon,\gamma\downarrow0$ with $\eta,B$ unchanged. This proves \eqref{eq:lowerh}. Proposition~\ref{prop:attack} proves the matching bound on $E(N)$, and Lemma~\ref{lem:globalstab} proves its asserted first-order stability. This completes the proof of Theorem~\ref{thm:global}.

\subsection{A stability consequence of the deletion ledger}
The proof above also applies to any transversal of size $h(N)+o(N\delta)$, since only first-order stability and the cardinality assumption $h=N/e+o(N)$ were used in the converse. It yields a constraint on the distribution of arithmetic damage at the sharp scale.
\begin{corollary}[Stability of the arithmetic cost profile]\label{cor:ledgerstab}
For an asymptotically optimal transversal $F$ with $|F|=h(N)+o(N\delta)$, fix the same $\eta,B$ as in the converse. Then the marked small-power sum satisfies $T=o(\delta)$. For the large-prime classification of Section~\ref{sec:repairglobal}, put
\[
 \mathcal E_{\gamma,\epsilon}(N)
 =\sum_{\substack{p>Y,\ v_p<v_*\\p\notin\mathcal D}}\frac{a-f(v_p)}p
  +\sum_{\substack{p>Y,\ v_p>v_*\\p\in\mathcal D}}\frac{f(v_p)-a}p.
\]
Then
\[
 \limsup_{N\to\infty}\frac{\mathcal E_{\gamma,\epsilon}(N)}{\delta}
 \ll_B\gamma+\epsilon.
\]
In particular, in the iterated limit $N\to\infty$ followed by $\gamma,\epsilon\downarrow0$, the failed-prime classification agrees with the cutoff $v_p<v_*$ up to $o(\delta)$ in prime reciprocal weight away from every fixed neighborhood of $v_*$. This is a cost-profile stability statement, not a description of the exact deleted vertices within each class.
\end{corollary}
\begin{proof}
Instead of discarding the slack in the optimization in Lemma~\ref{lem:ledger}, use the identity
\[
 \sum_{p\in\mathcal D}\frac{f(v_p)-a}{p}
 =-\sum_{p>Y}\frac{(a-f(v_p))_+}{p}+\mathcal E_{\gamma,\epsilon}(N).
\]
The proof of \eqref{eq:hprime} gives the same mass forcing, and the cost estimate now gives
\[
 |F|\ge N/e-\mathcal C(a)N\delta
 +(1-\eta-a-o(1))NT+N\mathcal E_{\gamma,\epsilon}(N)
 -O_B((\epsilon+\gamma)N\delta)-o(N\delta).
\]
Theorem~\ref{thm:global} and the near-optimality hypothesis therefore bound the two nonnegative slack terms by $O_B((\epsilon+\gamma)N\delta)+o(N\delta)$. The marked small-power sum is independent of $\epsilon,\gamma$; taking these to zero after $N\to\infty$ proves $T=o(\delta)$. The displayed bound on the large-prime classification follows for each fixed pair of repair parameters. On the compact intervals of exponents separated by a positive distance from $v_*$, the weights $|a-f(v)|$ have a fixed positive lower bound by strict monotonicity for $v>1$ (and $a>0$ for $v\le1$). This proves the final assertion with the indicated order of limits.
\end{proof}

\section{The near-logarithmic scale and companion entropy bounds}\label{sec:entropy}
The Dickman law determines the deletion fraction at fixed exponents, but it is insensitive to the distinction between zero and a small number of required deletions at $v=1$. The following elementary statement gives a pointwise bound in the linear logarithmic window.
\begin{proposition}[Linear logarithmic window]\label{prop:logwindow}
For each fixed $0<c<1$, $\sigma(p,x)=0$ for all $1\le x\le c\log p$ when $p$ is sufficiently large. For every fixed $A>0$, uniformly for $1\le x\le A\log p$,
\[
 \sigma(p,x)\ll_A \frac{x}{\log_2 p}.
\]
Here $\log_j$ denotes the $j$-fold iterated natural logarithm, for sufficiently large arguments.
\end{proposition}
\begin{proof}
The prime number theorem gives $\log\lcm(1,\ldots,\fl{c\log p})=(c+o(1))\log p$. Hence this lcm times $H_{\fl{c\log p}}$ is less than $p$, so every nonempty reciprocal numerator is positive and less than $p$. For the second claim, take a fixed sufficiently small $c_1>0$ as in the proof of the local upper bound and delete integers having a prime-power divisor above $c_1\log p$. If $x\le c_1\log p$ no deletion is needed; otherwise the count is at most
\[
 x\sum_{\substack{c_1\log p<q\le A\log p\\q\ {\rm prime}}}q^{-1}
 +O(x/(\log p)^{1/2})\ll_A x/\log_2p,
\]
by Mertens' theorem and the prime-power tail. The retained lcm argument is exactly the same as before.
\end{proof}

For comparison with the above pointwise estimates, the companion manuscript \cite{N02} uses the distinct-sum entropy and its inverse
\[
 s(n)=\log\left|\left\{R(S):S\subseteq[1,n]\right\}\right|,\qquad
 b(t)=\min\{n:s(n)\ge\log t\}.
\]
It establishes $s(\fl{tn})\sim ts(n)$ for each fixed $t>0$, and
\[
 b(p)\asymp\frac{\log p\log_2 p}{\mathcal C_4(p)},
\]
where $\mathcal C_4(p)$ denotes the product of the iterated logarithms from $\log_4p$ onward, stopped at a fixed cutoff greater than three as in that manuscript. In particular $b(p)/\log p\to\infty$. Its modular coverage results control the uniform law on \emph{distinct rational values}, whereas its deletion-stable mixing theorem uses independent Bernoulli choices of denominators. The two laws need not coincide. We record the precise implications here separately: the following companion-dependent corollaries invoke those stated theorems and do not enter the proofs of Theorems~\ref{thm:local} and~\ref{thm:global}.

\begin{corollary}[Entropy bounds for the first zero sum, using N02]\label{cor:entropy}
Assume the entropy and modular coverage results of \cite{N02}. For each fixed $0<\varepsilon<1$, on a relative density-one set of primes,
\[
 \begin{aligned}
 \sigma(p,x)&=0&&\text{if }x\le\fl{(1-\varepsilon)b(p)},\\
 \sigma(p,x)&\ge1&&\text{if }x\ge\fl{(\tau+\varepsilon)b(p)},\quad x<p,
 \end{aligned}
\]
where $\tau\in(1,2)$ is the constant of the distinct-value full coverage theorem in \cite{N02}. In particular for every fixed $A>0$ there are no nonempty zero sums up to $A\log p$ for density-one primes, once they are sufficiently large.
\end{corollary}
\begin{proof}
For the first assertion apply the companion modular coverage theorem below the entropy inverse threshold. Its deletion-mass formulation says that the only zero-residue reciprocal subset of $[1,q]$ is the empty one in this range: if a nonempty one existed, deleting its complement would have mass strictly smaller than the full harmonic mass, contradicting $d(p,q)=H_q$. For the second assertion use the companion conclusion on the first nonempty zero sum $z(p)\le(\tau+\varepsilon/2)b(p)$. As $b(p)\to\infty$, integer roundings are harmless. Both hold outside sets of primes of relative density zero, and monotonicity in $x$ preserves the statements throughout the specified ranges. The last assertion follows since $b(p)/\log p\to\infty$.
\end{proof}

\begin{corollary}[Deletion budget in the mixing window, using N02]\label{cor:mix}
Assume the deletion-stable Bernoulli mixing theorem of \cite{N02}. There are positive constants $C,c$ such that for density-one primes and every
\[
 C\log p\log_2p\le x<p,
\]
we have
\[
 \sigma(p,x)\gg\frac{\log p}{\sqrt{\log_2p}\,\log_3p}.
\]
In fact after arbitrary deletions of at most $c\log p/(\sqrt{\log_2p}\,\log_3p)$ denominators, all residues are still represented by subsets of one pool inside $[1,x]$, with a nonempty representative for zero.
\end{corollary}
\begin{proof}
Use the rectangular block $A_X$ and the prime block $B_X$ of the companion theorem at scale $X<p\le2X$, and write $L_X=\log X$, $U_X=\log L_X$, $V_X=\log U_X$. Their union lies in $[1,C_0L_XU_X]$, $|A_X|\asymp_{C_0}L_X/V_X$, and $|B_X|\sim (C_0/10)L_X$. The mixing theorem permits deletion of a fixed small proportion of $A_X$ and at most $c_0 L_X/(\sqrt{U_X}V_X)$ members of $B_X$. Thus any deletion set of total size at most $cL_X/(\sqrt{U_X}V_X)$ meets both requirements for sufficiently small fixed $c$. For nonexceptional primes the surviving pool has Bernoulli residue probabilities $p^{-1}(1+O(e^{-c_1L_X/(\sqrt{U_X}V_X)}))$, uniformly in the deleted set and target. Take the sufficiently large fixed $C_0$ of the construction also with $(C_0/10)\log 2>1$; this is allowed in the companion construction. The number of subsets giving zero is then greater than one, since the surviving prime block alone has cardinality $(C_0/10+o(1))L_X$, whereas $\log p=L_X+O(1)$. Hence at least one zero subset is nonempty. The exceptional count in each dyadic prime interval is $O(Xe^{-c_2L_X/(\sqrt{U_X}V_X)})=o(X/\log X)$. Enlarging the height constant absorbs the dyadic endpoints and rounding; the result follows for the full stated range of $x$.
\end{proof}
These estimates do not identify the exact onset of nonempty zero sums for every prime or the minimal deletion fraction at $x$ comparable to $b(p)$. In particular distinct-value entropy near coverage is not automatically a deletion-stable fixed-target statement. The pointwise local Dickman theorem at fixed exponent $v>1$ is unconditional with respect to the companion entropy theory.

\section{Scope and further questions}\label{sec:scope}
The local results and the elementary global attack retain the original content of the Dickman note. The new matching global converse uses a full Dickman repair ledger, and the scalar carrier argument ensures that every corrected large-prime block is compatible with one common actual rational lattice. No matching conclusion is inferred merely from the local blocking threshold. The first-order result of Liu--Sawhney and the classical smooth-number estimate are credited explicitly. The fine-scale and coarse-scale exact completion arguments are reproduced here; only standard prime and sieve estimates enter them. The separate near-logarithmic companion corollaries require the entropy and mixing theorems as stated in \cite{N02}.

The second-order converse and its cost-profile stability refinement concern the asymptotic extremal problem; the numerical evaluation of the coefficient is a separate computation. The related preprint \cite{HHKK} is cited for its local nonsmooth-set assertion, not as an input to the global proof. The companion-dependent statements above are not used in the main theorem. The exact all-primes onset in the $x\asymp b(p)$ range, a sharp remainder in the global expansion, and a classification of finite extremizers remain open here. In particular the first-order symmetric-difference stability does not imply that every optimal deletion pattern is a single initial segment plus the canonical large-prime attack at distance $o(N\delta_N)$.

\end{document}